\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=28mm,bottom=29mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{21,65,93}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Unequal left and right Krull dimensions of Noetherian domains},pdfauthor={Riki Kase},pdfsubject={Noncommutative ring theory}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\theoremstyle{plain}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\textit{Left and right Krull dimensions}\hfil Riki Kase\quad\thepage}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
    {\LARGE\bfseries\@title\par}\vspace{10pt}%
    {\large\@author\par}\vspace{10pt}%
  \endgroup}
\makeatother
\title{Unequal left and right Krull dimensions\\of Noetherian domains}
\author{Riki Kase}
\date{}
\newcommand{\Kdim}{\operatorname{Kdim}}
\newcommand{\dev}{\operatorname{dev}}
\newcommand{\Up}{\mathcal{U}}
\newcommand{\NN}{\mathbb{N}_0}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dl}{d_{\ell}}
\newcommand{\dr}{d_r}
\newcommand{\op}{\mathrm{op}}
\begin{document}
\maketitle

\begin{abstract}
We answer both parts of Test Problem 9 in the appendix of Goodearl and
Warfield negatively. For every positive integer $\delta$ and for
$\delta=\omega$ we construct a left and right Noetherian domain
whose left and right Krull dimensions, in the sense of Rentschler
and Gabriel, are $(2,\delta+1)$. They differ for $\delta\ge2$.
The dimensions can therefore differ even when both are
finite, and finiteness on one side need not pass to the other. All
the domains have classical Krull dimension one. The construction uses
a single element $c$ for which the submodules of $A/Ac$ correspond
to final segments of the natural numbers, whereas those of $A/cA$
correspond to upper sets in a prescribed partially ordered set.
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction}

Let $A$ be an associative ring with identity. Write
\[
  \dl(A)=\Kdim({}_A A),\qquad \dr(A)=\Kdim(A_A)
\]
for the Krull dimensions of its regular modules in the sense of
Rentschler and Gabriel~\cite{RG}. These dimensions measure descending
chains of one-sided ideals by the dimensions of their successive
quotients. The classical Krull dimension, by comparison, is defined
using two-sided prime ideals.

Must $\dl(A)$ and $\dr(A)$ agree if $A$ is left and right Noetherian?
This is Test Problem~9(a) of Goodearl and Warfield
\cite[Appendix, p.~323]{GW}. Part~(b) asks about bimodules that
are Noetherian on both sides. Lenagan proved that a Noetherian
bimodule has dimension zero on one side if and only if it does on
the other \cite{Len}, \cite[Corollary~8.13]{GW}. Over fully bounded
Noetherian rings, Jategaonkar proved equality of the two dimensions
for every Noetherian bimodule \cite[Theorem~2.3]{Jat},
\cite[Theorem~15.15]{GW}. See also \cite[Section~4.6]{Woodward}.
Reyes discusses the question after
\cite[Corollary~7.6]{Reyes} and proves equality for left Noetherian
principal right ideal rings in \cite[Corollary~7.7]{Reyes}.
For a ring fully bounded Noetherian on both sides, each dimension
agrees with the classical Krull dimension by the comparison theorem of
Gordon and Robson~\cite[Theorem~8.12]{GR}, \cite[Theorem~15.13]{GW}, discussed also in
\cite[Section~5.3]{Woodward}. We give a negative answer to the
general question, even for domains. By a domain we mean a nonzero
ring without zero divisors, with no assumption of commutativity.

\begin{theorem}\label{thm:main}
Let $\omega$ be the first infinite ordinal. For every
$\delta\in\{1,2,3,\ldots\}\cup\{\omega\}$ there is a left and right
Noetherian domain $A_\delta$ such that
\[
  \bigl(\dl(A_\delta),\dr(A_\delta)\bigr)=(2,\delta+1).
\]
Every nonzero two-sided prime ideal of $A_\delta$ is maximal, and at
least one such prime exists. Thus $A_\delta$ has classical Krull
dimension one. The opposite domain has the same prime spectrum and
realizes $(\delta+1,2)$.
\end{theorem}

The parameter $\delta=1$ gives $(2,2)$. For $\delta\ge2$, the regular
$(A_\delta,A_\delta)$-bimodule is Noetherian on each side and has
unequal dimensions. This gives the negative answer to part~(b)
with identical coefficient rings.

In particular, $A_2$ gives the pair $(2,3)$ and $A_\omega^{\op}$
has right dimension $2$ and left dimension $\omega+1$. Consequently
no finite upper bound on the left dimension follows even from the
exact value $2$ on the right. These examples do not address the
case of right dimension one.

One motivation for prescribing infinitely many simultaneous
divisibility conditions came from Shaul's work on injective dimension
\cite[Section~3]{Shaul}. The auxiliary ring $R$ in that section is
isomorphic to its opposite \cite[Proposition~3.23]{Shaul}. To separate
the two module Krull dimensions we use different orders to control
left and right multiplication.

The construction starts with a partially ordered set $P$ and a
listing of its elements that respects the order. Let $\Up(P)$ be
the lattice of upper sets of $P$, ordered by inclusion. For a
distinguished element $c$ of the ring we will obtain
\begin{equation}\label{eq:target}
  \operatorname{Sub}({}_A(A/Ac))\cong\Up(\NN),\qquad
  \operatorname{Sub}((A/cA)_A)\cong\Up(P),
\end{equation}
where $\NN=\{0,1,2,\ldots\}$ has its usual order. For example, the
choice $P=\NN^2$ gives a chain on the left and a lattice containing
incomparable upper sets on the right. The difference in dimensions
comes from the sizes of the intervals in descending chains in these
two lattices.

The main step is to arrange both actions in~\eqref{eq:target} with
one associative multiplication. We define an integer-valued function
on pairs of indices satisfying a triangle inequality. The two orders
describe equality in that inequality when we fix the last or the
first vertex, respectively. The differences between the two sides of
the inequality give exponents in the multiplication law. A second
family of indeterminates ensures that products of nonzero elements
remain nonzero. We then show that every nonzero one-sided ideal meets
a commutative coefficient ring and that the quotients arising from
all its prime factors admit uniform dimension bounds. This last step
passes from the two particular modules in~\eqref{eq:target} to the
full ideal lattices.

\section{Deviation and module dimension}\label{sec:dev}

We recall the descending-chain definition of deviation for bounded
posets. A singleton has deviation $-1$, a symbol smaller than every
ordinal. For an ordinal $\alpha$, the condition $\dev X\le\alpha$
means that for every chain $x_0\ge x_1\ge\cdots$ in $X$, all but
finitely many intervals $[x_{i+1},x_i]$ have deviation strictly less
than $\alpha$. The latter condition means that the interval is a
singleton or satisfies the bound for some ordinal $\beta<\alpha$.
This recursively defines upper bounds. For a nonsingleton the least
ordinal bound, when it exists, is the deviation. In particular,
$\dev X\le 0$ means that $X$ satisfies the descending chain condition.

For a module $M$ on either side, $\Kdim M$ is the deviation of its
submodule lattice. Since the interval $[L,U]$ is the submodule
lattice of $U/L$, the definition uses precisely the successive
quotients of descending chains of submodules. In particular
$\Kdim 0=-1$. We abbreviate the ascending chain condition to ACC.

\begin{lemma}\label{lem:bounds}
An order embedding $X\hookrightarrow Y$ transfers ACC and any upper
bound on deviation from $Y$ to $X$. A finite product of posets
satisfying ACC satisfies ACC. The deviation of a nonempty finite
product is bounded by the maximum of the deviations of its factors
whenever these exist.
\end{lemma}

\begin{proof}
An order embedding preserves strict chains and restricts to an
embedding on each interval. Applying the definition to the image of
a descending chain and using transfinite induction on the bound
proves the first assertion. For the product, each coordinate of an
ascending chain eventually stabilizes. To prove the deviation bound
$\alpha$, use induction again, the case of singleton factors being
immediate. In a descending chain discard the finitely many indices
exceptional for any of the coordinates at the bound $\alpha$.
At each remaining index the interval is a product of coordinate
intervals whose deviations are all less than $\alpha$. Their finite
maximum is still less than $\alpha$, so the induction hypothesis
applies to that product. The maximum may depend on the index.
\end{proof}

\begin{lemma}\label{lem:exact}
In an exact sequence $0\to N\to M\to Q\to0$, the module $M$ is
Noetherian if and only if $N$ and $Q$ are. If the outer dimensions
exist, then
\[
  \Kdim M=\max\{\Kdim N,\Kdim Q\}.
\]
\end{lemma}

\begin{proof}
Identify $N$ with a submodule of $M$ and write $\pi\colon M\to Q$.
For $V\subseteq U\subseteq M$ there is an exact sequence
\[
  0\longrightarrow (U\cap N)/(V\cap N)
  \longrightarrow U/V
  \longrightarrow \pi(U)/\pi(V)\longrightarrow0.
\]
Indeed the kernel in $U/V$ is $((U\cap N)+V)/V$.
Applying this to successive terms of an ascending chain proves
stabilization once the intersections and images stabilize. For a
descending chain and an ordinal bound $\alpha$ on both outer
dimensions, the two outer successive quotients have dimensions
less than $\alpha$ for all sufficiently large indices. By induction
on $\alpha$ the middle quotient has dimension less than $\alpha$
there as well, starting with the case of two zero outer quotients.
This proves the upper bound. The reverse implications follow since
the submodule lattices of $N$ and $Q$ occur as intervals in that
of $M$.
\end{proof}

For a poset $P$, a subset $U$ is an upper set if $x\in U$ and
$x\le y$ imply $y\in U$. We will use two elementary facts about
$\Up(P)$. For an induced subposet $Y\subseteq P$, taking upward
closure in $P$ embeds $\Up(Y)$ into $\Up(P)$, since restriction
to $Y$ recovers the original upper set. Also, for $V\subseteq U$
in $\Up(P)$ there is an isomorphism
\begin{equation}\label{eq:interval}
  [V,U]\ \cong\ \Up(U\setminus V),\qquad W\longmapsto W\setminus V.
\end{equation}
Its inverse adjoins $V$. In particular, if finitely many induced
subposets cover $U\setminus V$, restriction embeds this interval
into the product of their upper-set lattices.

\section{An ordered set and a multiplication law}\label{sec:ring}

\subsection{Equality in a triangle inequality}

Suppose $P$ is a countably infinite poset with a least element $\xi_0$ and is equipped with a
bijective enumeration $\xi_0,\xi_1,\ldots$ satisfying
\[
  \xi_i\le_P\xi_j\ \Longrightarrow\ i\le j .
\]
The existence of such an enumeration is a hypothesis. We construct
it for our examples in Section~\ref{sec:orders}. Put
$\epsilon(i,j)=0$ if $\xi_i\le_P\xi_j$ and $\epsilon(i,j)=1$
otherwise. Define
\[
 d(i,j)=
 \begin{cases}
   0 & \text{if } i\ge j,\\
   j-i+\epsilon(i,j) & \text{if } i<j .
 \end{cases}
\]

\begin{lemma}\label{lem:distance}
For all $i,j,k\in\NN$ we have
$d(i,k)\le d(i,j)+d(j,k)$. Moreover,
\begin{align}
 d(j,i)+d(i,0)=d(j,0)&\quad\Longleftrightarrow\quad i\le j,
 \label{eq:leftzero}\\
 d(0,i)+d(i,j)=d(0,j)&\quad\Longleftrightarrow\quad \xi_i\le_P\xi_j .
 \label{eq:rightzero}
\end{align}
\end{lemma}

\begin{proof}
The inequality is immediate for $i\ge k$. If $i\le j\le k$,
transitivity gives
$\epsilon(i,k)\le\epsilon(i,j)+\epsilon(j,k)$, as required.
If $j<i<k$ or $i<k<j$, the right side is at least $k-i+1$.
Finally $d(j,0)=0$ and $d(0,j)=j$. Thus the first equality asks
that $d(j,i)=0$, and the second asks that $i+d(i,j)=j$. The latter
requires $i\le j$ and $\epsilon(i,j)=0$.
\end{proof}

\subsection{The coefficient ring}

Let $G=\bigoplus_{i\in\NN} C_2$, written as the finite subsets of
$\NN$ with symmetric difference as addition. Its zero is the empty
set. Define
\[
  \lambda(0)=0,\qquad \lambda(g)=1+\max g\quad(g\ne0).
\]
Each $G_m=\{g:\lambda(g)\le m\}$ is a finite subgroup, and
$\lambda$ maps onto $\NN$. If $\lambda(g)\ne\lambda(h)$, then
$\lambda(g+h)=\max\{\lambda(g),\lambda(h)\}$.

Take two families of commuting indeterminates and put
\[
 B=\mathbb Q[Y_g:g\in G][Z_i:i\in\NN],\quad
 S=\{f\in B:Y_g\nmid f\text{ for every }g\in G\},\quad
 H=S^{-1}B .
\]
Each $Y_g$ is prime, so $S$ is multiplicatively closed and excludes
zero. Identify $B$ with its image in $H$ and write $c_g=Y_g$ in
$H$. The action $\sigma_g(Y_h)=Y_{g+h}$, $\sigma_g(Z_i)=Z_i$
preserves $S$, giving an action of $G$ on $H$ by automorphisms.

\begin{lemma}\label{lem:coeff}
The elements $c_g$ are pairwise nonassociate primes in $H$, each
$H/(c_g)$ is a field, and every nonzero element of $H$ is a unit
times a finite product of the $c_g$, with repetitions allowed.
\end{lemma}

\begin{proof}
For $f\in B$ we have $c_g\mid f$ in $H$ exactly when $Y_g\mid f$
in $B$, since $Y_g$ divides no allowed denominator. This proves
primality and nonassociation. If $x\in H$ is outside $(c_g)$, write
$x=uf$ with $u$ a unit and $f\in B$. Choose a variable $Z_i$ absent
from $f$. Then $s=f+Y_gZ_i$ is outside $(Y_g)$, and no $Y_h$ with
$h\ne g$ divides its coefficient of $Z_i$. Hence $s\in S$ and
$x(us)^{-1}\equiv1\pmod{c_g}$. Finally, successively remove any
$Y_g$ dividing a nonzero numerator. Its total degree in the $Y$
variables decreases at every step. The remaining numerator belongs
to $S$.
\end{proof}

\subsection{Multiplication}

For $z,w\in G$ put $D(z,w)=d(\lambda(z),\lambda(w))$. Given
$g,h\in G$, set
\[
 m_{g,h}(z)=D(z,z+g)+D(z+g,z+g+h)-D(z,z+g+h).
\]
Lemma~\ref{lem:distance} gives $m_{g,h}(z)\ge0$. For
$\lambda(z)>\max\{\lambda(g),\lambda(h)\}$ the three vertices
have the same level, so $m_{g,h}(z)=0$. The support is therefore
finite. Write $\ind_g$ for the indicator vector of $g$ and
$Z^v=\prod_i Z_i^{v_i}$ for a finitely supported exponent vector.
The structure constants
\[
  C_{g,h}= Z^{\ind_{g\cap h}}\prod_{z\in G}Y_z^{m_{g,h}(z)}
\]
are nonzero elements of $B$. On the free left $H$-module
$A=A(P)=\bigoplus_{g\in G}H e_g$ define multiplication by
distributivity and the rule
\begin{equation}\label{eq:mult}
  (x e_g)(y e_h)=x\,\sigma_g(y)\, C_{g,h}\,e_{g+h}
  \qquad (x,y\in H).
\end{equation}

\begin{lemma}\label{lem:assoc}
The multiplication is associative with identity $e_0$.
\end{lemma}

\begin{proof}
We have $C_{0,g}=C_{g,0}=1$. Since $\sigma_g\sigma_h=\sigma_{g+h}$,
associativity reduces to
\[
 C_{g,h}C_{g+h,k}=\sigma_g(C_{h,k})C_{g,h+k}.
\]
On either side the exponent of $Y_z$ is the sum of $D$ along the
three edges of the path
\[
 z,\quad z+g,\quad z+g+h,\quad z+g+h+k
\]
minus $D(z,z+g+h+k)$. In particular the first factor on the right
contributes $m_{h,k}(z+g)$ since $-g=g$. For the $Z$ exponents use
\begin{equation}\label{eq:carry}
 \ind_g+\ind_h=\ind_{g+h}+2\ind_{g\cap h}.
\end{equation}
Twice the exponent vector on either side is
$\ind_g+\ind_h+\ind_k-\ind_{g+h+k}$.
\end{proof}

The identity for $C_{g,h}$ is the cocycle identity familiar from
crossed products. Here the values need not be units. For example,
if $g\ne0$ then $c_0$ divides $C_{g,g}$, whereas $C_{0,g}=1$.
These divisibilities determine the transitions in Section~\ref{sec:cyclic}.

Identify $H$ with $He_0$. The identity $e_g y=\sigma_g(y)e_g$
also gives a free right $H$-basis $(e_g)_{g\in G}$ for $A$.
This algebra is not finitely generated over $\mathbb Q$.
Any finite set of elements is supported on a finite subgroup of $G$,
and multiplication preserves that support bound.
The distinction between left and right coefficients matters, since
an element of $H$ need not commute with the $e_g$.

\begin{proposition}\label{prop:domain}
The ring $A$ is a domain.
\end{proposition}

\begin{proof}
Take nonzero $x,y\in A$. Clear the denominators of the left
coefficients of $x$ by multiplying on the left by $u\in S$, and
those of the right coefficients of $y$ by multiplying on the right
by $v\in S$. Both multipliers are units. Since $\sigma_g$ preserves
$B$, the left coefficients of $yv$ also lie in $B$. As
$(ux)(yv)=u(xy)v$, we can assume that both elements have left
coefficients in $B$.

Order the finite exponent vectors of the $Z$ variables by comparing
at the largest index where they differ, the larger entry giving the
larger vector. This total order is preserved by addition. For
$0\ne f\in B$ let $\nu(f)$ be its largest $Z$ exponent vector, with
coefficients taken in $\mathbb Q[Y_g:g\in G]$. This coefficient ring
is a domain, so
\[
 \nu(f t)=\nu(f)+\nu(t),\qquad \nu(\sigma_g(f))=\nu(f)
 \qquad(0\ne f,t\in B).
\]
Assign to a nonzero homogeneous summand the weight
$w(f e_g)=2\nu(f)+\ind_g$. Reduction modulo two recovers the group
index $g$. By~\eqref{eq:mult} and~\eqref{eq:carry},
\[
 w((f e_g)(t e_h))=w(f e_g)+w(t e_h).
\]
Each of $x$ and $y$ has a unique summand of greatest weight, since
distinct group indices have different indicator vectors. Their
product has strictly greater weight than every other pairwise
product. In its group component all the other terms have strictly
smaller leading $Z$ exponent, so its leading coefficient survives.
This gives $xy\ne0$.
\end{proof}

\begin{lemma}\label{lem:meet}
Every nonzero left ideal and every nonzero right ideal of $A$ meets
$H$ nontrivially.
\end{lemma}

\begin{proof}
For $0\ne t\in A$ choose $m$ so that $t$ belongs to the subring
$A^{(m)}=\bigoplus_{g\in G_m}H e_g$. Right multiplication by $t$
is an injective left $H$-linear map on $A^{(m)}$. Compose it with
projection onto the components other than $e_0$. The resulting map
of free $H$-modules has source rank $|G_m|$ and target rank
$|G_m|-1$. It has nonzero kernel, as one sees by passing to the
fraction field of $H$ and clearing denominators. Thus some $x\ne0$
satisfies $0\ne xt\in H$. Left multiplication by $t$ on the free
right $H$-module $A^{(m)}$ gives $0\ne ty\in H$ in the same way.
\end{proof}

\section{The submodules of the cyclic quotients}\label{sec:cyclic}

Fix $b\in G$ and put $a=\lambda(b)$. Consider the left and right
modules
\[
 L_b=A/Ac_b,\qquad R_b=A/c_bA .
\]
For $i,j\in\NN$ introduce two relations, each depending on $a$,
by the formulas
\begin{align}
 i\longrightarrow_\ell j
 &\quad\Longleftrightarrow\quad d(j,i)+d(i,a)=d(j,a),
 \label{eq:moveleft}\\
 i\longrightarrow_r j
 &\quad\Longleftrightarrow\quad d(a,i)+d(i,j)=d(a,j).
 \label{eq:moveright}
\end{align}
Call a set of indices closed under a relation if it contains $j$
whenever it contains $i$ and the corresponding arrow holds.

\begin{proposition}\label{prop:cyclic}
The submodule lattices of $L_b$ and $R_b$ are order isomorphic
to the families of subsets of $\NN$ closed under
$\longrightarrow_\ell$ and $\longrightarrow_r$, respectively.
For $b=0$ these give the two isomorphisms in~\eqref{eq:target}
with $c=c_0$.
\end{proposition}

\begin{proof}
Index the image of $e_g$ in either quotient by $z=g+b$.
The identities
\[
  e_g c_b=c_{g+b} e_g,\qquad c_b e_g=e_g c_{g+b}
\]
show that on restriction to $H$, acting on the appropriate side,
each module is a direct sum of components indexed by $z\in G$.
The component indexed by $z$ is a copy of the field $H/(c_z)$
generated by the image of $e_{z+b}$.

Every $H$-submodule is a sum of whole components. Indeed, in a
vector of finite support with nonzero $z$-component, multiply on
the acting side by the product of the $c_w$ over the other indices
$w$ in the support. This kills those components while leaving a
nonzero vector at $z$, by Lemma~\ref{lem:coeff}. That vector
generates the entire $z$-component.

To pass from index $z$ to $z'$ the only possible homogeneous
degree is $s=z+z'$. Put $i=\lambda(z)$ and $j=\lambda(z')$.
On the left the product
\[
  e_s e_{z+b}= C_{s,z+b} e_{z'+b}
\]
survives exactly when $c_{z'}$ does not divide its coefficient.
The exponent of $Y_{z'}$ is
\[
  m_{s,z+b}(z')=D(z',z)+D(z,b)-D(z',b),
\]
so survival is equivalent to~\eqref{eq:moveleft}. On the right
the product is
\[
  e_{b+z} e_s=C_{b+z,s} e_{b+z'} .
\]
Its coefficient is written on the left. In that convention membership
in $c_bA$ is tested by divisibility by $c_b$ in every component.
Here the exponent of $Y_b$ is
\[
 m_{b+z,s}(b)=D(b,z)+D(z,z')-D(b,z'),
\]
giving~\eqref{eq:moveright}. Equivalently one can move the
coefficient to the right by $\sigma_{b+z'}$ and test divisibility
by $c_{z'}$. In either calculation, multiplying the generator by
any scalar on its acting side preserves a zero transition, since
commuting a scalar past $e_s$ applies an automorphism of $H$.

Both relations always allow $i=j$. Thus the presence of one
component forces the presence of all components at that level.
Every submodule consequently determines a closed set of levels.
Conversely, the direct sum of the components at the levels of a
closed set is stable under $H$ and every $e_s$, hence is an
$A$-submodule. These assignments preserve inclusion and are inverse
because each level occurs and each component is nonzero. At $b=0$
the relations are exactly the two orders of
Lemma~\ref{lem:distance}.
\end{proof}

\begin{example}
List $\NN^2$ in order of increasing coordinate sum, breaking ties
lexicographically. Then $\xi_1=(0,1)$ and $\xi_2=(1,0)$. For
$b=0$, level $1$ forces level $2$ on the left. On the right
$d(0,1)+d(1,2)=1+2>2=d(0,2)$. In fact the upper set generated by
$(0,1)$ gives a right submodule containing level $1$ and omitting
level $2$.
\end{example}

\begin{proposition}\label{prop:bounds}
Suppose that $\Up(P)$ satisfies ACC and has deviation $\delta$.
Then every $L_b$ and $R_b$ is Noetherian on its indicated side,
and
\[
 \Kdim L_b\le1,\qquad \Kdim R_b\le\delta.
\]
Both bounds are attained at $b=0$.
\end{proposition}

\begin{proof}
The upper sets of $\NN$ are the empty set and the tails
$[i,\infty)$. Their lattice satisfies ACC and has deviation one.
Indeed any interval with nonempty lower endpoint is finite, and
a descending chain can pass from a nonempty set to the empty set
at most once. The tails themselves form an infinite strict
descending chain.

For $j\ge i\ge a$ all three terms in~\eqref{eq:moveleft} vanish.
Thus an admissible set on the left is determined by a subset of
$\{0,\ldots,a-1\}$ and an upper set of $[a,\infty)$. Restriction
gives an order embedding into the product of a finite lattice and
a copy of $\Up(\NN)$.

For the right side partition the indices $i\ge a$ according to
the two values of $\epsilon(a,i)$. Within either class, if
$\xi_i\le_P\xi_j$ then
\[
 d(a,i)+d(i,j)=i-a+\epsilon(a,i)+j-i=d(a,j).
\]
The restriction of an admissible set to each class is therefore
upper in the order induced from $P$. Restricting to the finite
initial segment and these two classes, and taking upward closures
in $P$ for the latter, gives an order embedding into a finite
lattice times $\Up(P)^2$. Lemma~\ref{lem:bounds} gives both ACC
and the asserted bounds. The equalities at $b=0$ follow from
Proposition~\ref{prop:cyclic}.
\end{proof}

\section{From cyclic quotients to the regular modules}

\begin{theorem}\label{thm:formula}
Let $P$ have an enumeration as in Section~\ref{sec:ring}. If
$\Up(P)$ satisfies ACC and has deviation $\delta$, then $A(P)$
is a left and right Noetherian domain with
\[
 \dl(A(P))=2,\qquad \dr(A(P))=\delta+1.
\]
\end{theorem}

\begin{proof}
For nonzero $x,y\in H$ we have exact sequences of left and right
$A$-modules, respectively,
\begin{align*}
 0&\longrightarrow A/Ax \xrightarrow{\ \cdot y\ }
 A/A(xy)\longrightarrow A/Ay\longrightarrow0,\\
 0&\longrightarrow A/yA \xrightarrow{\ x\cdot\ }
 A/(xy)A\longrightarrow A/xA\longrightarrow0.
\end{align*}
The last maps are the natural projections. Their kernels are
$Ay/A(xy)$ and $xA/(xy)A$, and cancellation in the domain $A$
gives injectivity at the left of each sequence. Factoring a nonzero
$q\in H$ as in Lemma~\ref{lem:coeff} and applying
Lemma~\ref{lem:exact} and Proposition~\ref{prop:bounds} successively,
we find that $A/Aq$ and $A/qA$ are Noetherian and
\begin{equation}\label{eq:q}
 \Kdim(A/Aq)\le1,\qquad \Kdim(A/qA)\le\delta.
\end{equation}
For a unit $q$ the quotients are zero, which starts the induction.

Once an ascending chain of left ideals has a nonzero term,
Lemma~\ref{lem:meet} supplies a nonzero $q\in H$ in that term.
All subsequent terms contain $Aq$, so the chain stabilizes by the
Noetherian property of $A/Aq$. For right ideals the same argument
uses $qA$ and $A/qA$.

For a descending chain $I_0\supseteq I_1\supseteq\cdots$ of left
ideals, whenever $I_{i+1}\ne0$ we can choose
$0\ne q\in I_{i+1}\cap H$. Then $I_i/I_{i+1}$ is a subquotient
of $A/Aq$, so its dimension is at most one by~\eqref{eq:q}.
This choice of $q$ can vary with $i$. There is at most one strict
step to zero, giving $\dl(A)\le2$. Using the second bound
in~\eqref{eq:q} for right ideals gives $\dr(A)\le\delta+1$.

For the reverse bounds put $c=c_0$. Right and left multiplication
by $c^i$, respectively, give isomorphisms
\[
  L_0\cong Ac^i/Ac^{i+1},\qquad
  R_0\cong c^iA/c^{i+1}A \qquad (i\ge0),
\]
again by cancellation. The two descending chains thus have
successive quotients of dimensions $1$ and $\delta$ at every step.
This rules out the bounds $1$ and $\delta$ for the respective
regular modules. In particular, if $\delta=\omega$, each right
successive quotient already has dimension $\omega$, forcing the
successor $\omega+1$.
\end{proof}

\section{Upper sets of grids and of their union}\label{sec:orders}

We will use the following criterion for ACC on $\Up(P)$. Suppose
every infinite sequence in $P$ has terms $x_i\le x_j$ with $i<j$.
An infinite strictly ascending chain $U_0\subsetneq U_1\subsetneq
\cdots$ of upper sets would yield a sequence
$x_i\in U_{i+1}\setminus U_i$. If $i<j$ then $x_i\in U_j$ and
$x_j\notin U_j$, precluding such a pair.

\begin{lemma}\label{lem:grid}
For each $n\in\NN$ let $P_n=\NN^n$ have the coordinate order,
with $P_0$ a singleton. Then $\Up(P_n)$ satisfies ACC and
$\dev\Up(P_n)=n$.
\end{lemma}

\begin{proof}
Every infinite sequence of natural numbers has an infinite
nondecreasing subsequence, by taking a repeated value or successively
choosing larger values if each occurs only finitely often. Applying
this in turn to the $n$ coordinates proves the criterion for ACC.

For $n=0$ the upper-set lattice has two elements. Assume the formula
for $n-1$, where $n\ge1$. Given $U\supseteq V\ne\varnothing$ in
$\Up(P_n)$, choose $v\in V$. Each $x\in U\setminus V$ has $x_i<v_i$
for some coordinate $i$. Hence $U\setminus V$ is covered by its
intersections with finitely many slices $x_i=t$, $0\le t<v_i$.
Each slice is a copy of $P_{n-1}$. By~\eqref{eq:interval} and
upward closure within each slice, $[V,U]$ embeds in a finite product
of copies of $\Up(P_{n-1})$, so its deviation is at most $n-1$.
If the difference is empty the interval is a singleton. A descending
chain can have at most one strict step to the empty set, giving the
upper bound $n$. Conversely the sets
$\{x\in P_n:x_1\ge m\}$, $m\in\NN$, form a descending chain with
each successive difference a full copy of $P_{n-1}$. Its adjacent
intervals have deviation $n-1$, proving the lower bound.
\end{proof}

For $n\ge1$ the all-zero vector is least in $P_n$, and listing
points by increasing coordinate sum, breaking ties
lexicographically, gives the required enumeration. To achieve
deviation $\omega$ we put an order on the disjoint union
\[
 P_\omega=\bigsqcup_{n\ge0}\{n\}\times P_n,\qquad
 w(n,x)=n+\sum_{i=1}^n x_i .
\]
Use the coordinate order within each layer and for $n\ne m$ put
\[
 (n,x)\le(m,y)\quad\Longleftrightarrow\quad w(n,x)<m .
\]

\begin{lemma}\label{lem:layers}
The poset $P_\omega$ admits the required enumeration, its upper-set
lattice satisfies ACC, and $\dev\Up(P_\omega)=\omega$.
\end{lemma}

\begin{proof}
Layer numbers are nondecreasing along comparisons, and weights
increase strictly along strict comparisons. In a pair of consecutive
comparisons with a change of layer, the first weight is less than
the last layer number. This proves transitivity, and antisymmetry
follows from strict increase of weight. Layer zero consists of the
least element. There are finitely many points of each weight, so
listing by weight with arbitrary tie breaking works.

If the layer numbers of a sequence are unbounded, a later term has
layer number larger than the weight of the first term. If bounded,
some layer contains an infinite subsequence and the argument of
Lemma~\ref{lem:grid} applies there. Thus the ACC criterion holds.

For $U\supseteq V\ne\varnothing$ choose $v\in V$ of weight $w$.
The whole of every layer of index greater than $w$ belongs to $V$.
Consequently $[V,U]$ embeds by restriction to the first $w+1$
layers into $\prod_{n=0}^w\Up(P_n)$ and has deviation at most $w$.
Each such bound is finite, which suffices for the upper bound
$\omega$ on the whole lattice. Conversely each $P_n$ is an induced
subposet, so $\Up(P_n)$ embeds by upward closure into
$\Up(P_\omega)$. No finite bound is possible.
\end{proof}

\section{Two-sided ideals and classical dimension}\label{sec:classical}

The two-sided quotients are much smaller than the one-sided
quotients used to compute the regular module dimensions. Here we
use only the construction in Section~\ref{sec:ring}.

\begin{proposition}\label{prop:finite}
For every nonzero proper two-sided ideal $J$ of $A(P)$, the factor
$A(P)/J$ has finite length as a left $H$-module.
\end{proposition}

\begin{proof}
Write $A=A(P)$ and choose $0\ne q\in J\cap H$ by
Lemma~\ref{lem:meet}. Write $q=u\prod_{i=1}^m c_{b_i}$, where $u$
is a unit, $m\ge1$, and put $F=\{b_1,\ldots,b_m\}$. For
$g\notin F+F$, the sets $F$ and $g+F$ are disjoint, since
$b_i=g+b_j$ would imply $g=b_i+b_j$. By Lemma~\ref{lem:coeff}
each $c_{b_i}$ is therefore relatively prime to $\sigma_g(q)$.
Multiplying the corresponding congruences modulo $\sigma_g(q)$
shows that $q$ is invertible modulo $\sigma_g(q)$, even if factors
repeat. As both $qe_g$ and $e_g q=\sigma_g(q)e_g$ belong to $J$,
we obtain $e_g\in J$ for every $g\notin F+F$.

It follows that there is a surjection of left $H$-modules
\[
 \bigoplus_{g\in F+F} H/(q)\longrightarrow A/J,\qquad
 (\bar h_g)_g\longmapsto \sum_{g\in F+F}h_ge_g+J .
\]
The ideals generated by the successive partial products of the
$c_{b_i}$ give a filtration of $H/(q)$ with factors $H/(c_{b_i})$
by cancellation in $H$. Each factor is simple. Thus the length of
$A/J$ over $H$ is at most $m|F+F|$.
\end{proof}

\begin{proposition}\label{prop:prime}
The classical Krull dimension of $A(P)$ is one.
\end{proposition}

\begin{proof}
If $J$ is a nonzero two-sided prime, $T=A(P)/J$ is prime and left
Artinian by Proposition~\ref{prop:finite}, since all its left ideals
are $H$-submodules. To see directly that $T$ is simple, let $L$ be a
minimal nonzero left ideal of $T$. Its annihilator has zero product
with the nonzero ideal $LT$, so primeness gives
$\operatorname{ann}_T(L)=0$. The descending chain condition on left
ideals gives finitely many $v_1,\ldots,v_s\in L$ whose left
annihilators intersect in zero. Indeed a minimal finite intersection
is contained in every such annihilator. Hence
$t\mapsto(tv_1,\ldots,tv_s)$ embeds the left regular module
into $L^s$, so it is semisimple. Any proper two-sided ideal $I$
has a nonzero left ideal complement $K$. Then
$IK\subseteq I\cap K=0$, whence $I(KT)=0$ and primeness forces
$I=0$. This proves maximality of $J$.

For existence of a nonzero prime consider the map
\[
 A(P)\longrightarrow H/(c_0),\qquad
 \sum_g x_ge_g\longmapsto x_0+(c_0).
\]
Only products with $g=h$ contribute to the degree-zero component.
For $g\ne0$ the exponent $m_{g,g}(0)=\lambda(g)$ is positive,
so all such terms vanish modulo $c_0$. The term with $g=h=0$ gives
the product of the degree-zero coefficients. The map is therefore
a surjective ring homomorphism to a field. Its kernel contains
$c_0\ne0$. Since $A(P)$ is a domain, zero is also prime. Thus the
maximum number of strict inclusions in a prime chain is one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $A_\delta=A(P_\delta)$ using the enumerations in
Section~\ref{sec:orders}. Lemmas~\ref{lem:grid} and~\ref{lem:layers}
give the hypotheses of Theorem~\ref{thm:formula} with the indicated
$\delta$. Proposition~\ref{prop:prime} gives the classical dimension.
Passage to the opposite ring exchanges the two one-sided ideal
lattices and preserves the ordered set of two-sided primes.
\end{proof}

\paragraph{Scope of formal verification.}
The Lean~4 theorem \texttt{RingResearch.problem5\_pairs} in
\texttt{ModulePairs.lean} proves the existence of two-sided
Noetherian domains realizing $(2,3)$, $(2,\omega+1)$ and
$(\omega+1,2)$. It uses the successive-quotient definition on the
left regular module of the ring and of its opposite.
The equivalence with deviation of the submodule lattice is
\texttt{RingResearch.krullEq\_iff}. The general statement for
arbitrary positive integers $\delta$ and the classical dimension
calculation in Section~\ref{sec:classical} are proved only on paper.

The formal statements described above were checked locally using Lean 4.36.0 and Mathlib revision
\href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}}.

\paragraph{Use of AI.}
Riki Kase selected the research questions and directed the investigation.
OpenAI's ChatGPT and Codex were used to develop the construction and
proofs, to prepare and check the Lean formalization, and to write the
English manuscript.

\end{document}